\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage[authoryear,round]{natbib}
\usepackage{microtype,booktabs,longtable}
\usepackage[hidelinks]{hyperref}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Prim}{\operatorname{Prim}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\GE}{\operatorname{GE}}
\newcommand{\E}{\operatorname{E}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\B}{\mathcal B}
\newcommand{\U}{\mathcal U}
\newcommand{\Comp}{\mathcal C}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/combinatorial-geometry-and-topology-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\title{Grothendieck's reconstruction from basis triangles:\\the additive envelope and all its symmetries\thanks{Mathematics and text produced by GPT-6 Astra (OpenAI), ChatGPT Pro mode, with separate same-model checks; abstract and opening rewritten by Claude Fable~5.2 (Anthropic) at effort max. No human has checked the paper. Our text is dedicated to the public domain under CC0 1.0.}}
\author{}
\date{3 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $A$ be a nonzero commutative ring additively generated by its units. We determine the abelian group generated by the primitive vectors of $A^2$ subject to the relations $[a+b]=[a]+[b]$ for bases $(a,b)$: it is the direct sum of one copy of $A^2$ for each connected component of the basis graph. This settles a proposal in Grothendieck's Montpellier notes for recovering a free module of rank two from its primitive vectors, their basis triangles, and multiplication by units. The unit-equivariant triangle symmetries are exactly the families of linear maps chosen independently on the components; by the component theorem of Blunck and Havlicek, all of them are linear precisely when $\GE_2(A)=\GL_2(A)$. For continuous real or complex functions on a nonempty compact Hausdorff space, the components are the homotopy classes of maps to the circle or the three-sphere. The mathematics and text were produced and separately checked by GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Fable~5.2 (Anthropic) at effort max rewrote the abstract and the opening; no human has checked them.
\end{abstract}

\section{The reconstruction question and the main theorems}

At cote~79, scans~81--82, Grothendieck proposes recovering an automorphism of a free module of rank two from its action on basis triangles and scalar units, subject to additive generation of the ring by its units. His argument marks the required elementary-generation assertion for verification. At scan~83, (23)--(24), he proposes a second route: form the free abelian group on primitive vectors and impose only the additions belonging to bases and the antipodal relations \citep{Grothendieck79}. We determine this abelian group and the full symmetry group of the structure. Both answers are governed exactly by the connected components of the basis graph: the elementary operations on a basis see a connected part of the geometry of primitive vectors, and not the entire module.

The abelian group is a direct sum of copies of $A^2$, one for each component (Theorem~\ref{thm-basis-envelope}, proved in Section~\ref{sec-basis-presentation}). A symmetry of the triangle structure is linear on each component, and the matrices on different components can be chosen independently (Theorem~\ref{thm-basis-symmetries}, Section~\ref{sec-basis-symmetries}). So each of the two routes succeeds exactly when the basis graph is connected, that is, when $\GE_2(A)=\GL_2(A)$, by the component theorem of Blunck and Havlicek. This is the case for fields, for $\Z$ and for the rings $\Z/n\Z$ (Corollary~\ref{cor-basis-arithmetic}). For rings of continuous real or complex functions the components are the homotopy classes of maps to a sphere (Theorem~\ref{thm-basis-functions}, Section~\ref{sec-basis-functions}), and already for the real functions on the circle there are infinitely many; the kernel and the symmetries are written out for that ring in Section~\ref{sec-basis-examples}.

\subsection{Definitions and conventions}

Let $A$ be a nonzero commutative ring with identity, and put $M=A^2$. Vectors are columns. A vector $a=(a_1,a_2)^t$ is \emph{primitive}, or \emph{unimodular}, if $Aa_1+Aa_2=A$. We write $M^*=\Prim(A^2)$. The superscript here denotes primitive vectors, whereas $A^\times$ denotes the multiplicative group of units. Two vectors form a basis precisely when their determinant is a unit.

\begin{definition}[Basis graph and triangles]\label{def-basis-graph}
The graph $\B(A)$ has vertex set $M^*$, with an edge between $a$ and $b$ if $\det(a,b)\in A^\times$. Its set of connected components is $\Comp(A)$. A \emph{basis triangle} is the unordered three-element set
\[
                         \{a,b,-a-b\}
\]
for a basis $(a,b)$ of $M$. A \emph{unit-equivariant triangle symmetry} is a bijection $F:M^*\to M^*$ such that $F(ua)=uF(a)$ for every $u\in A^\times$ and such that $F$ and $F^{-1}$ send basis triangles to basis triangles.
\end{definition}

Every pair in a basis triangle is a basis. Consequently the three vectors are distinct, also in characteristics two and three. The determinant of an ordered pair of its vertices has a well-defined class in $A^\times/\{1,-1\}$: a permutation changes it by at most a sign. We call this the \emph{determinant type} of the triangle. Retaining each type is a stronger requirement than retaining the untyped set of triangles.

\begin{definition}[Universal additive presentation]\label{def-basis-envelope}
Let $\U(A^2)$ be the abelian group with one generator $[a]$ for every $a\in M^*$ and the relations
\begin{equation}\label{eq-basis-relations}
 [-a]=-[a],\qquad [a+b]=[a]+[b]
                 \quad\text{if }\det(a,b)\in A^\times.
\end{equation}
There is a canonical homomorphism
\[
 q_A:\U(A^2)\longrightarrow (A^2,+),\qquad [a]\longmapsto a.
\]
No scalar-linearity relations are imposed on this presentation.
\end{definition}

\begin{remark}[Redundant antipodal relation]\label{rem-basis-antipodal}
The antipodal relation is redundant, even without additive unit generation. Choose a complement $b$ of $a$. Both $(a,b)$ and $(a+b,-a)$ are bases, so the two basis-addition relations give $[a+b]=[a]+[b]$ and $[b]=[a+b]+[-a]$. Subtracting gives $[-a]=-[a]$. We keep both relations displayed to match Grothendieck's proposed presentation.
\end{remark}

An additive map on all of $M$ restricts to a map satisfying the equations in \eqref{eq-basis-relations}. The converse is the question: do those partially specified additions already force every additive relation in $M$? The answer is affirmative in each individual connected component, under the following ring hypothesis.

Throughout Theorems~\ref{thm-basis-envelope} and~\ref{thm-basis-symmetries}, assume that the additive group of $A$ is generated by $A^\times$. Equivalently, every element of $A$ is a finite sum of units, because the negative of a unit is again a unit. The number of summands is allowed to depend on the element. In particular this is not a bound on unit-sum length.

\subsection{Three main theorems}

\begin{maintheorem}[The complete additive presentation]\label{thm-basis-envelope}
Let $A$ be a nonzero commutative unital ring additively generated by its units. For each $c\in\Comp(A)$, let $M_c$ be a copy of the additive group $A^2$. Then
\begin{equation}\label{eq-basis-main-isomorphism}
 \Phi_A:\U(A^2)\xrightarrow{\ \sim\ }
                 \bigoplus_{c\in\Comp(A)}M_c,
 \qquad [a]\longmapsto a\text{ in }M_{c(a)},
\end{equation}
is a canonical isomorphism, where $c(a)$ is the component containing $a$. Under this isomorphism, $q_A$ is summation of the coordinates. Thus $q_A$ is surjective, and it is an isomorphism if and only if $\B(A)$ is connected. After choosing $c_0\in\Comp(A)$, there is an isomorphism
\begin{equation}\label{eq-basis-main-kernel}
 \bigoplus_{c\ne c_0}(A^2,+)\xrightarrow{\ \sim\ }\ker q_A,
 \qquad x\text{ in the }c\text{ summand}\longmapsto
                 \Phi_A^{-1}(x_c-x_{c_0}).
\end{equation}
All direct sums are algebraic direct sums, with finite support for each element.
\end{maintheorem}

The theorem gives the exact answer to the additive question of scan~83. It does not merely exhibit relations missing from the proposed presentation. There are no additional missing relations inside a component, and every failure of injectivity comes from comparing different copies of the same additive module.

Let $\E_2(A)$ be the group generated by elementary matrices, and let $\GE_2(A)$ be the subgroup of $\GL_2(A)$ generated by elementary matrices and invertible diagonal matrices. The standard component $c_0$ contains $e_1=(1,0)^t$ and $e_2=(0,1)^t$.

\begin{maintheorem}[All triangle symmetries]\label{thm-basis-symmetries}
Under the hypotheses of Theorem~\ref{thm-basis-envelope}, every unit-equivariant triangle symmetry has a unique description
\begin{equation}\label{eq-basis-piecewise}
                         F(a)=L_c a\quad(a\in c),
\end{equation}
where $L_c\in\GL_2(A)$ for each $c\in\Comp(A)$ and the assignment $c\mapsto L_c(c)$ is a permutation of $\Comp(A)$. Conversely, every such family defines a unit-equivariant triangle symmetry. It preserves every determinant type if and only if
\[
                         \det L_c\in\{1,-1\}\quad(c\in\Comp(A)).
\]
The stabilizer of $c_0$ in $\GL_2(A)$ is $\GE_2(A)$. Choosing a matrix identifying $c_0$ with each component gives a noncanonical group isomorphism
\begin{equation}\label{eq-basis-wreath}
 \Aut_{A^\times}(\text{basis triangles})
       \cong \GE_2(A)^{\Comp(A)}\rtimes\Sym(\Comp(A)),
\end{equation}
where the product on the right is unrestricted and the symmetric group permutes its factors. In particular, every unit-equivariant triangle symmetry is globally $A$-linear if and only if $\B(A)$ is connected, equivalently $\GE_2(A)=\GL_2(A)$. The same equivalence holds if one restricts to symmetries preserving every determinant type.
\end{maintheorem}

The component and stabilizer assertions in this theorem are the actual-vector form of the classical theorem of \citet[Theorem~3.2]{BlunckHavlicek2001}; they are not a new component theorem. The new assertion is the exhaustion of all symmetries of this specific triangle structure by the matrices in \eqref{eq-basis-piecewise}. Without that exhaustion, the ability to choose some transformations independently on disconnected components gives only examples, rather than a classification.

\begin{maintheorem}[Continuous-function rings]\label{thm-basis-functions}
Let $X$ be a nonempty compact Hausdorff space, let $\mathbb K$ be $\R$ or $\C$, let $d=\dim_\R\mathbb K$, and put $A=C(X,\mathbb K)$. Every element of $A$ is a sum of two units. A vector $a\in A^2$ is primitive exactly when $a(x)\ne0$ for every $x\in X$. Its normalized map
\[
 \widehat a:X\longrightarrow S^{2d-1},\qquad
                         \widehat a(x)=a(x)/\|a(x)\|
\]
induces a bijection
\begin{equation}\label{eq-basis-homotopy-components}
                  \Comp(A)\xrightarrow{\ \sim\ }[X,S^{2d-1}].
\end{equation}
Here brackets mean unbased homotopy classes. Therefore
\begin{equation}\label{eq-basis-function-envelope}
 \U(C(X,\mathbb K)^2)
       \cong\bigoplus_{\alpha\in[X,S^{2d-1}]}(C(X,\mathbb K)^2,+),
\end{equation}
and Theorem~\ref{thm-basis-symmetries} describes all its unit-equivariant triangle symmetries. For $X=S^{2d-1}$ the components are indexed by degree $k\in\Z$, the constant component has index zero, and
\begin{equation}\label{eq-basis-sphere-kernel}
 \ker q_A\cong\bigoplus_{k\in\Z\setminus\{0\}}
                         (C(S^{2d-1},\mathbb K)^2,+).
\end{equation}
For a finite CW complex $X$ and $\mathbb K=\R$, the index set in \eqref{eq-basis-function-envelope} may equivalently be written $H^1(X;\Z)$.
\end{maintheorem}

The real-circle case computes the entire kernel, which winding examples alone only detect. The complex three-sphere gives the same phenomenon with degree in dimension three. No metrizability, CW structure, or dimension bound on $X$ is needed for \eqref{eq-basis-homotopy-components}. We use ordinary cohomology only in the stated real finite-CW case; we do not identify $[X,S^3]$ with a cohomology group for general $X$.

\subsection{Relation to the literature}

The natural audience is the geometry of projective lines over rings, unimodular rows, and unstable linear groups. \citet[Theorem~3.2]{BlunckHavlicek2001} identify the connected components of the distant graph and their $\GE_2$ stabilizers. Their Section~4 identifies the corresponding wreath-product mechanism for generalized chain geometries, and their Theorem~4.1 constructs transformations of disconnected geometries that are not induced by a single semilinear map. Those results already explain why disconnectedness can obstruct global rigidity. Our vertices are primitive vectors themselves, with their prescribed scalar-unit action and the relation $a+b+(-a-b)=0$. We prove an exact additive presentation for these vectors and use it to classify all their unit-equivariant triangle symmetries.

\citet[Theorem~3.3 and Corollary~3.5]{Hutchinson2022} give the component description for the graph of unimodular rows modulo units and relate its clique complex to unstable $K$-theory. The group denoted $U(A)$ in that work is the kernel of a group presentation for $\E_2(A)$; it is different from the abelian group $\U(A^2)$ in Definition~\ref{def-basis-envelope}. The complexes of \citet[arXiv version~2, Section~4, Lemmas~4.1--4.2]{MirzaiiTorres2025} also use primitive vectors modulo scalar units. Those homological constructions do not impose the basis-addition relations on actual vectors that are used here.

A different universal construction is the weak Mennicke symbol of \citet[Section~3.2, p.~293; Theorem~4.1, p.~297]{VanderKallen1989}. Its defining relations identify unimodular rows under elementary matrices. Our actual-vector symbol does not make that identification: $[e_1]$ and $[e_1+e_2]$ already have different images under $q_A$. The universal presentations therefore answer different questions. The same paper's Theorem~7.7, p.~311, gives a classical real-function comparison with cohomotopy in its stated stable range.

For rings of functions, the relationship between unimodular rows and cohomotopy is classical. \citet[Introduction, topological comparison theorem; Section~5]{Lerbet2024} explains the comparison with van der Kallen's group law in its stable range and proves a motivic analogue. Theorem~\ref{thm-basis-functions} concerns a graph component set in rank two and its additive envelope. Its direct proof works for arbitrary compact Hausdorff $X$, without a stable-range group law on cohomotopy. The familiar degree and circle-cohomology identifications are used with their usual hypotheses \citep[Corollary~4.25, p.~361; Theorem~4.57 and the following discussion, pp.~393--394]{Hatcher2002}.

The recent treatment of refined scissors congruence by \citet[Section~2]{Torres2026} again uses free abelian groups on tuples of projective primitive vectors and their alternating deletion boundary. Its homology and Bloch--Wigner sequences concern that complex. The generators and relations differ from the actual-vector basis-addition quotient in Definition~\ref{def-basis-envelope}; no scissors-congruence or group-homology calculation is inferred from our presentation.

The integer and finite-residue instances of $q_A$ were proved in the companion treatment of Grothendieck's modular triangulations \citep[Theorem~7.1]{Triangulations2026}. We state those instances below to identify their place in the general answer.

\section{Proof overview}

All defining relations lie in a single connected component of the basis graph. Thus the presentation first separates into independent component presentations. The substantive issue is whether one of these presentations can contain more than a copy of $A^2$. Fix a basis $(e,f)$ in the component. A unit increment changes $[f+te]$ by $[ue]$. Expressing a scalar as a sum of units and telescoping therefore constructs an additive map on the whole line $Ae$ without assuming scalar relations. The same construction on $Af$ gives an additive inverse to the vector map. To show that it reaches every primitive vector in the component, compare bases sharing one vector and transport the construction along a finite graph path. The unit-generation hypothesis is used precisely in these telescoping and comparison steps.

For a triangle symmetry, scalar-unit equivariance supplies the antipodal relation and the triangle condition supplies additivity on basis pairs. The additive presentation then extends the symmetry separately on each component. Unit equivariance, first on primitive vectors and then on all sums, promotes each extension to an $A$-linear map. Applying the same argument to the inverse proves invertibility. The classical component stabilizer then expresses the resulting group as a wreath product.

The continuous-function calculation has two directions. A basis gives a pointwise nonvanishing straight-line homotopy between its columns. Conversely, compactness subdivides any homotopy into finitely many uniformly close pairs. Each close pair has a common explicit complementary vector, so it is connected by two edges of the basis graph. This is why a topological homotopy class is exactly a graph component, including for nonmetrizable compact spaces. Degree then gives the two sphere examples. The counterexamples at the end distinguish additive unit generation, unit equivariance, and preservation of basis pairs.

\section{The additive presentation on a component}\label{sec-basis-presentation}

This section proves Theorem~\ref{thm-basis-envelope} without inserting any module relations into Definition~\ref{def-basis-envelope}.

\begin{lemma}[Completion and separation of relations]\label{lem-basis-component-split}
Every primitive vector extends to a basis. Every relation in \eqref{eq-basis-relations} is supported in one component of $\B(A)$. If $\U_c$ is the abelian presentation with generators $[a]$, $a\in c$, and the relations supported in $c$, then
\[
                         \U(A^2)=\bigoplus_{c\in\Comp(A)}\U_c.
\]
The map $q_A$ restricts to a vector homomorphism $q_c:\U_c\to A^2$.
\end{lemma}
\begin{proof}
Write $a=(x,y)^t$ and choose $r,s\in A$ with $rx+sy=1$. Then $b=(-s,r)^t$ satisfies $\det(a,b)=1$. This proves completion and shows that there are no isolated vertices. If $(a,b)$ is a basis, then $a+b$ is adjacent to both $a$ and $b$. Also $a$ and $-a$ are both adjacent to any complement of $a$. The generators in either type of relation consequently lie in one component. The free abelian group on all primitive vectors is the direct sum of the free groups on the component sets, and its relation subgroup is the direct sum of their relation subgroups. Taking the quotient proves the asserted splitting.
\end{proof}

\begin{lemma}[Scalar increments from basis additions]\label{lem-basis-increments}
Assume $A$ is additively generated by units. Fix a basis $(e,f)$ in a component $c$. The maps
\begin{equation}\label{eq-basis-alpha}
 \alpha_e(t)=[f+te]-[f],\qquad
 \alpha_f(t)=[e+tf]-[e]\qquad(t\in A)
\end{equation}
are additive maps from $(A,+)$ to $\U_c$. For every unit $u$,
\[
                         \alpha_e(u)=[ue],\qquad\alpha_f(u)=[uf].
\]
For all $t\in A$ and $u\in A^\times$,
\begin{equation}\label{eq-basis-unit-coordinate}
                         [te+uf]=\alpha_e(t)+\alpha_f(u).
\end{equation}
\end{lemma}
\begin{proof}
For every $t\in A$ and unit $v$, the pair $(f+te,ve)$ is a basis, since its determinant is $-v\det(e,f)$. Its relation is
\begin{equation}\label{eq-basis-unit-increment}
                  [f+(t+v)e]-[f+te]=[ve].
\end{equation}
If $t=v_1+\cdots+v_r$ with all $v_i$ units, successive use of \eqref{eq-basis-unit-increment} gives
\begin{equation}\label{eq-basis-telescope}
                         \alpha_e(t)=\sum_{i=1}^r[v_i e].
\end{equation}
The right side is independent of the chosen unit decomposition because it equals the left side in the given presentation. Concatenating decompositions of $s$ and $t$ shows that $\alpha_e(s+t)=\alpha_e(s)+\alpha_e(t)$. The empty decomposition treats zero. Taking a one-term decomposition proves $\alpha_e(u)=[ue]$. Interchanging $e$ and $f$ proves the assertions for $\alpha_f$.

The same calculation may be started at the primitive vector $uf$. Indeed $(uf+se,ve)$ is a basis whenever $u,v$ are units. Telescoping along the same decomposition of $t$ gives
\[
                         [uf+te]-[uf]=\sum_{i=1}^r[v_i e]=\alpha_e(t).
\]
Together with $[uf]=\alpha_f(u)$, this is \eqref{eq-basis-unit-coordinate}.
\end{proof}

\begin{lemma}[Compatibility between frames]\label{lem-basis-frame-compatibility}
For a basis $(e,f)$ in $c$, define an additive map
\begin{equation}\label{eq-basis-frame-map}
 T_{e,f}:A^2\longrightarrow\U_c,\qquad
                  T_{e,f}(se+tf)=\alpha_e(s)+\alpha_f(t).
\end{equation}
Then $q_cT_{e,f}=\id$. If two bases in $c$ share a vector, their maps $T$ are equal. Consequently $T_{e,f}(a)=[a]$ for every primitive $a\in c$.
\end{lemma}
\begin{proof}
The coordinates of a vector in a basis are unique. Lemma~\ref{lem-basis-increments} therefore makes \eqref{eq-basis-frame-map} an additive map. The definitions give $q_c\alpha_e(s)=se$ and $q_c\alpha_f(t)=tf$, proving the first assertion.

Consider a second basis $(e,g)$ sharing its first vector with $(e,f)$. There are $t\in A$ and $u\in A^\times$ with $g=te+uf$. For each unit $\lambda$, \eqref{eq-basis-unit-coordinate}, applied to $\lambda t$ and $\lambda u$, gives
\[
 T_{e,f}(\lambda g)=\alpha_e(\lambda t)+\alpha_f(\lambda u)
                         =[\lambda g].
\]
It also gives $T_{e,f}(\lambda e)=[\lambda e]$. The construction of $T_{e,g}$ has these same values on every unit multiple of $e$ and $g$. Those vectors generate the additive group $A^2$: express each coefficient in the basis $(e,g)$ as a sum of units. Thus $T_{e,f}=T_{e,g}$. Interchanging the order of a basis leaves its map $T$ unchanged by its definition. This also proves equality for bases sharing their second vector or sharing a vector in different positions.

Now take a finite graph path from $e$ to $a$. Its consecutive edges are bases sharing a vertex. The original basis $(e,f)$ and the first edge also share $e$. Repeated comparison makes all their maps $T$ equal. For the last edge the construction sends its endpoint $a$ to $[a]$, because $1$ is a unit. This proves the final assertion. The zero-length path is covered by the same value at $e$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-basis-envelope}]
For each component choose a basis $(e,f)$ in it, which exists by Lemma~\ref{lem-basis-component-split}. Lemma~\ref{lem-basis-frame-compatibility} proves $q_cT_{e,f}=\id$ on $A^2$ and $T_{e,f}q_c=\id$ on every generator of $\U_c$. Hence $q_c$ is an isomorphism, and its inverse is independent of the chosen basis. Summing these isomorphisms in the splitting of Lemma~\ref{lem-basis-component-split} proves \eqref{eq-basis-main-isomorphism}. The formula on generators proves that the isomorphism is canonical and that $q_A$ is summation.

Each component summand maps onto $A^2$, so $q_A$ is surjective. A summation map from one copy is injective. From two distinct copies it is not: for any nonzero $x\in A^2$, the element $x_c-x_{c_0}$ is nonzero and maps to zero. This proves the connectedness criterion. Finally, a finite family $(x_c)_c$ with sum zero has $x_{c_0}=-\sum_{c\ne c_0}x_c$. Thus it is uniquely the sum of the elements $x_c-x_{c_0}$ in \eqref{eq-basis-main-kernel}. That formula is both injective and surjective onto the kernel.
\end{proof}

\begin{corollary}[Universal maps and the induced module structure]\label{cor-basis-universal-maps}
Under the hypotheses of Theorem~\ref{thm-basis-envelope}, let $H$ be an abelian group. A function $h:M^*\to H$ satisfying
\[
 h(-a)=-h(a),\qquad h(a+b)=h(a)+h(b)
                       \quad\text{for every basis }(a,b)
\]
extends uniquely on each component to an additive homomorphism $h_c:A^2\to H$. These extensions may be chosen independently for different components. Moreover, $\U(A^2)$ has a canonical $A$-module structure transported through \eqref{eq-basis-main-isomorphism}; for a unit $u$ this action sends $[a]$ to $[ua]$.
\end{corollary}
\begin{proof}
The presentation gives a unique homomorphism $\U(A^2)\to H$, and the direct-sum description in Theorem~\ref{thm-basis-envelope} identifies such homomorphisms with independent homomorphisms from its summands. Scalar multiplication in the direct sum defines the stated module structure. A unit multiple $ua$ is in the same component as $a$, since both are adjacent to a complement of $a$. Therefore its image under \eqref{eq-basis-main-isomorphism} is $u$ times the image of $[a]$, proving the last assertion.
\end{proof}

\section{Symmetries and the classical component stabilizer}\label{sec-basis-symmetries}

We now use the computed presentation to recover every symmetry, and distinguish this conclusion from the known geometry of components.

\begin{lemma}[From triangles to partial addition]\label{lem-basis-triangle-addition}
A unit-equivariant triangle symmetry $F$ is an automorphism of $\B(A)$ and satisfies
\[
 F(-a)=-F(a),\qquad F(a+b)=F(a)+F(b)
                         \quad\text{for every basis }(a,b).
\]
Its inverse has the same properties.
\end{lemma}
\begin{proof}
The edges of $\B(A)$ are exactly the pairs contained in basis triangles. Preservation in both directions therefore makes $F$ a graph automorphism. Taking the scalar unit $-1$ gives the antipodal equation. The three vectors in every basis triangle sum to zero. Applying this to the image of $\{a,b,-a-b\}$ gives
\[
                         F(a)+F(b)-F(a+b)=0.
\]
The definition is symmetric in $F$ and $F^{-1}$; unit equivariance of the inverse follows by applying $F$ to the desired identity.
\end{proof}

\begin{proposition}[Linear extension on each component]\label{prop-basis-linear-extension}
Under additive generation by units, a unit-equivariant triangle symmetry has a unique matrix $L_c\in\GL_2(A)$ on each component $c$, as in \eqref{eq-basis-piecewise}.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem-basis-triangle-addition} and Corollary~\ref{cor-basis-universal-maps}, $F|_c$ extends uniquely to an additive map $L_c:A^2\to A^2$. The inverse symmetry has an additive extension on $F(c)$. The composites agree with the identity on the primitive vectors of the corresponding components. Those primitive vectors generate $A^2$ additively, either by Theorem~\ref{thm-basis-envelope} or by unit decompositions in a basis. Hence the extensions are mutually inverse additive maps.

For a unit $u$ and a primitive $a\in c$, the vector $ua$ lies in $c$ by Corollary~\ref{cor-basis-universal-maps}, so
\[
                         L_c(ua)=F(ua)=uF(a)=uL_c(a).
\]
Write an arbitrary $x\in A^2$ as a finite sum of primitive vectors in $c$. Additivity extends this equality to $L_c(ux)=uL_c(x)$. Given any $r\in A$, write $r=u_1+\cdots+u_s$ with all $u_i$ units. Then
\[
 L_c(rx)=\sum_i L_c(u_i x)=\sum_i u_i L_c(x)=rL_c(x).
\]
Thus $L_c$ is $A$-linear, and its additive inverse is also $A$-linear. It belongs to $\GL_2(A)$. A component contains a basis, so its values on the primitive vectors determine this matrix uniquely.
\end{proof}

\begin{proposition}[Component stabilizer, after Blunck--Havlicek]\label{prop-basis-ge2}
For every nonzero commutative unital ring $A$, without a unit-generation assumption, the natural action of $\GL_2(A)$ on $\Comp(A)$ is transitive, the stabilizer of $c_0$ is $\GE_2(A)$, and
\[
                    c_0=\GE_2(A)e_1.
\]
In particular $\Comp(A)$ is a singleton if and only if $A$ is a $\GE_2$-ring.
\end{proposition}
\begin{proof}
The projective-line version is \citet[Theorem~3.2]{BlunckHavlicek2001}. Here is the short passage to the convention of actual column vectors. Multiplication by a scalar unit does not change a component, since a vector and a unit multiple share a complement. Quotienting primitive vectors by scalar units therefore induces a bijection on connected components: projective adjacency is exactly basis adjacency of representatives, and representatives of one projective point are connected by a two-edge path. This bijection is $\GL_2(A)$-equivariant. The component action and its stabilizer are consequently exactly those of the cited theorem (transpose changes its row convention to our column convention). Its orbit formula gives $c_0=\GE_2(A)e_1$ because scalar-unit multiples are already included in $\GE_2(A)$. This proves the assertions in the present convention.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-basis-symmetries}]
Proposition~\ref{prop-basis-linear-extension} supplies the unique matrices. Since $F$ is a graph automorphism, they induce a permutation of the components. Conversely, each $L_c\in\GL_2(A)$ sends the entire component $c$ bijectively to the component $L_c(c)$. If those images permute the components, the combined map is a bijection on $M^*$. A triangle is contained in one component, and a linear map sends its basis to a basis and preserves its zero sum. Scalar-unit multiples also remain in one component. Thus the combined map and its inverse preserve triangles and commute with scalar units.

For a basis $(a,b)$ in $c$,
\[
                         \det(L_ca,L_cb)=\det(L_c)\det(a,b).
\]
Every basis determinant is a unit. Its class modulo $\{1,-1\}$ is unchanged if and only if $\det L_c$ belongs to that subgroup. This proves the determinant-type criterion, including the case $1=-1$.

By Proposition~\ref{prop-basis-ge2}, choose $H_c\in\GL_2(A)$ with $H_c(c_0)=c$. If $F$ induces $\pi\in\Sym(\Comp(A))$, its component matrices are uniquely expressible as
\[
                         L_c=H_{\pi(c)}g_cH_c^{-1},\qquad
                         g_c\in\GE_2(A).
\]
Conversely, an arbitrary family of these $g_c$ and an arbitrary permutation $\pi$ define a symmetry. Composition is the permutation action on the independent factors, which is the unrestricted wreath product in \eqref{eq-basis-wreath}. No finiteness of the set of nonidentity $g_c$ is needed for a permutation of $M^*$.

If the graph is connected, Proposition~\ref{prop-basis-linear-extension} has only one matrix and proves global linearity. If there are at least two components, let $F$ act on $c_0$ by the nonidentity elementary shear $I+E_{12}$ and act identically on every other component. The shear stabilizes $c_0$ by Proposition~\ref{prop-basis-ge2}, so this defines a symmetry. A global matrix inducing it would fix a basis in a different component, hence be the identity. But $F(e_2)=e_1+e_2\ne e_2$, a contradiction. The shear has determinant one, so the same example proves the converse even among symmetries preserving every determinant type. This completes the theorem.
\end{proof}

\begin{corollary}[The exact fixed-frame criterion]\label{cor-basis-fixed-frame}
Suppose $A$ is additively generated by units. Every unit-equivariant triangle symmetry fixing one basis is the identity if and only if $\GE_2(A)=\GL_2(A)$. In particular the conclusion holds if $\SL_2(A)=\E_2(A)$, or if $\E_2(A)$ acts transitively on primitive vectors.
\end{corollary}
\begin{proof}
When $\GE_2(A)=\GL_2(A)$, Theorem~\ref{thm-basis-symmetries} gives one global matrix, and fixing a basis makes it the identity. If the graph is disconnected, take the componentwise shear constructed in that theorem and choose the fixed basis in a different component. This gives a nonidentity symmetry fixing a basis. Finally, either stated sufficient condition implies that every primitive vector lies in the standard component; apply Proposition~\ref{prop-basis-ge2}.
\end{proof}

\section{Continuous functions and homotopy classes}\label{sec-basis-functions}

This section proves the topological description directly, retaining arbitrary compact Hausdorff parameter spaces.

\begin{lemma}[Units, primitive vectors, and complements]\label{lem-basis-function-algebra}
For $A=C(X,\mathbb K)$ as in Theorem~\ref{thm-basis-functions}, units are exactly the nowhere-zero functions, every function is a sum of two units, and primitive vectors are exactly the pointwise nonzero vectors. For a unit vector $v=(v_1,v_2)^t$ the continuous vector
\begin{equation}\label{eq-basis-conjugate-complement}
                         Jv=(-\overline{v_2},\overline{v_1})^t
\end{equation}
satisfies $\det(v,Jv)=1$.
\end{lemma}
\begin{proof}
A multiplicative inverse forces a function to have no zeros; a nowhere-zero continuous function has its continuous reciprocal. Given $f\in A$, choose a positive real constant $c>\|f\|_\infty$. The functions $f+c$ and $-c$ have no zeros and sum to $f$.

A Bezout identity for the two coordinates of $a$ shows they cannot vanish simultaneously. Conversely, if $a(x)\ne0$ everywhere, put $h=|a_1|^2+|a_2|^2$. This is a positive continuous function, and
\[
                  \frac{\overline{a_1}}h a_1+
                  \frac{\overline{a_2}}h a_2=1.
\]
Thus $a$ is primitive. Finally \eqref{eq-basis-conjugate-complement} gives determinant $|v_1|^2+|v_2|^2=1$. Complex conjugation is the identity in the real case.
\end{proof}

\begin{lemma}[A homotopy gives a finite basis path]\label{lem-basis-homotopy-path}
Two primitive vectors in $C(X,\mathbb K)^2$ are in the same component of $\B(A)$ if and only if their normalized maps to $S^{2d-1}$ are homotopic.
\end{lemma}
\begin{proof}
If $(a,b)$ is a basis, its determinant is nowhere zero. For $0\le t\le1$, the vector $(1-t)a(x)+tb(x)$ cannot vanish: in the interior of the interval this would be a nontrivial $\mathbb K$-linear dependence of the two columns at $x$, and at an endpoint it would contradict primitivity. Normalizing this straight-line homotopy connects $\widehat a$ and $\widehat b$. Concatenation proves that graph paths preserve homotopy class.

Conversely, suppose $H:X\times[0,1]\to S^{2d-1}$ is a homotopy. The map $t\mapsto H_t$ is continuous for the uniform norm. To verify this without assuming that $X$ is metrizable, fix $t_0$ and $\varepsilon>0$. For every $x\in X$, continuity near $(x,t_0)$ gives a product neighborhood on which $H(y,t)$ is within $\varepsilon/2$ of $H(x,t_0)$, and shrinking the neighborhood in $X$ ensures the same bound for $H(y,t_0)$. A finite subcover of $X$ gives one interval about $t_0$ on which $\|H_t-H_{t_0}\|_\infty<\varepsilon$. Thus the uniform-norm continuity follows. Its domain $[0,1]$ is compact, so it is uniformly continuous. Choose a partition $0=t_0<\cdots<t_r=1$ such that consecutive slices $u=H_{t_i}$ and $v=H_{t_{i+1}}$ satisfy $\|u-v\|_\infty<1$.

Set $w=Jv$. Lemma~\ref{lem-basis-function-algebra} gives $\det(v,w)=1$, while
\[
 \det(u,w)=u_1\overline{v_1}+u_2\overline{v_2}.
\]
By Cauchy--Schwarz,
\[
 \bigl|\det(u(x),w(x))-1\bigr|
          =|\langle u(x)-v(x),v(x)\rangle|<1
\]
at every point. Hence this determinant is nowhere zero and is a unit. Both $(u,w)$ and $(v,w)$ are bases, so $u$ and $v$ are joined by a two-edge path. Concatenating over the partition connects the normalized endpoint vectors.

Lastly, $a$ and $\widehat a$ share the complement $J\widehat a$: their determinants with it are respectively $\|a\|$ and $1$, both units. They are in the same graph component. Applying this at both endpoints yields a path between the original primitive vectors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-basis-functions}]
Lemma~\ref{lem-basis-function-algebra} verifies the ring hypothesis and the description of primitive vectors. Every map $X\to S^{2d-1}$ is itself a primitive vector, so normalization is surjective on homotopy classes. Lemma~\ref{lem-basis-homotopy-path} proves that its fibers are precisely the graph components. This proves \eqref{eq-basis-homotopy-components}. Apply Theorems~\ref{thm-basis-envelope} and~\ref{thm-basis-symmetries} to obtain the additive envelope and all the symmetry conclusions.

For $S^1$ and $S^3$, unbased self-homotopy classes are classified by degree, with the constant class of degree zero \citep[Corollary~4.25, p.~361]{Hatcher2002}. For $S^3$, based and unbased classes agree because the target is simply connected. For $S^1$, forgetting the basepoint quotients by the conjugation action on $\pi_1(S^1)=\Z$, which is trivial. Thus both index sets are $\Z$. Formula~\eqref{eq-basis-main-kernel} gives \eqref{eq-basis-sphere-kernel}. For a finite CW complex in the real case, the standard unbased representing property $[X,S^1]\cong H^1(X;\Z)$ is \citet[Theorem~4.57 and its following discussion, pp.~393--394]{Hatcher2002}. This is the last assertion.
\end{proof}

\begin{corollary}[Function-ring reconstruction criterion]\label{cor-basis-function-rigidity}
For $A=C(X,\mathbb K)$ under the hypotheses of Theorem~\ref{thm-basis-functions}, the following are equivalent: $q_A$ is an isomorphism; every unit-equivariant triangle symmetry is globally linear; and $[X,S^{2d-1}]$ is a singleton. For real-valued functions on a finite CW complex this is equivalent to $H^1(X;\Z)=0$.
\end{corollary}
\begin{proof}
The equivalences are exactly Theorems~\ref{thm-basis-envelope}--\ref{thm-basis-functions}. In the last case the singleton is the zero cohomology class under the cited representing bijection.
\end{proof}

\section{Explicit obstructions and positive cases}\label{sec-basis-examples}

The following examples locate the original obstructions inside the complete description and test the hypotheses separately.

\begin{proposition}[Winding signs and the full circle kernel]\label{prop-basis-circle-examples}
Let $A=C(S^1,\R)$ and let $w(a)$ be the winding number of a primitive vector. For an arbitrary sequence $\epsilon=(\epsilon_k)_{k\in\Z}$, $\epsilon_k\in\{1,-1\}$, put
\[
                         F_\epsilon(a)=\epsilon_{w(a)}a.
\]
These maps form a subgroup isomorphic to $\prod_{k\in\Z}\{1,-1\}$ of the unit-equivariant triangle symmetries. Each preserves all determinant types and induces the identity on projective primitive vectors. Such a map is globally $A$-linear if and only if $\epsilon$ is constant.

Write, as functions of $\theta\in\R/2\pi\Z$,
\[
 x_k=(\cos k\theta,\sin k\theta)^t,\quad
 v_k=(\cos k\theta,1)^t,\quad
 z_k=(1,\sin k\theta)^t.
\]
For $k\ne0$, the element
\begin{equation}\label{eq-basis-eta}
                    \eta_k=[x_k]-[v_k]-[z_k]+[e_1]+[e_2]
\end{equation}
belongs to $\ker q_A$. Under \eqref{eq-basis-main-isomorphism}, its only nonzero components are $x_k$ in degree $k$ and $-x_k$ in degree zero. The $\eta_k$, $k\ne0$, generate a free abelian subgroup of the kernel, whose full value is \eqref{eq-basis-sphere-kernel}.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm-basis-functions}, winding classes are precisely the components. Multiplication by $-1$ stays in the same component. Choosing $L_k=\epsilon_k I$ in Theorem~\ref{thm-basis-symmetries} therefore gives the stated symmetries, with determinant $\epsilon_k^2=1$. Their composition is pointwise multiplication of the sign sequences. Each winding number occurs, because $x_k$ has winding $k$, so this subgroup representation is injective. Its action is projectively trivial since each image is a scalar-unit multiple of its source.

If a global matrix induces $F_\epsilon$, its values on $e_1,e_2$, both of winding zero, force it to be $\epsilon_0 I$. Evaluating on $x_k$ forces $\epsilon_k=\epsilon_0$ for all $k$. The converse is immediate from the same scalar matrix.

The vectors $v_k$ and $z_k$ have winding zero: the homotopies $(t\cos k\theta,1)^t$ and $(1,t\sin k\theta)^t$ connect them to $e_2$ and $e_1$ through primitive vectors. Pointwise,
\[
                         x_k-v_k-z_k+e_1+e_2=0.
\]
Thus \eqref{eq-basis-eta} maps to zero under $q_A$, and the component formula follows from Theorem~\ref{thm-basis-envelope}. In a finite relation $\sum_{k\ne0}n_k\eta_k=0$, projection to the $k$th summand gives $n_kx_k=0$. Evaluating its first coordinate at $\theta=0$ gives $n_k=0$. This proves the claimed independence.
\end{proof}

\begin{example}[Additive unit generation does not give elementary generation]\label{ex-basis-rotation}
In $A=C(S^1,\R)$, the matrix
\[
 R(\theta)=\begin{pmatrix}\cos\theta&-\sin\theta\\
                          \sin\theta&\cos\theta\end{pmatrix}
                         \in\SL_2(A)
\]
does not belong even to $\GE_2(A)$. Its first column has winding one, so Proposition~\ref{prop-basis-ge2} and Theorem~\ref{thm-basis-functions} exclude membership in the stabilizer of the constant component. In particular it is not elementary. One may also see the elementary obstruction directly: $I+fE_{ij}$ is joined to $I$ through $I+tfE_{ij}$; multiplying these paths makes the first column of every elementary matrix null-homotopic. This contradicts winding one. Every element of $A$ is nevertheless a sum of two units by Lemma~\ref{lem-basis-function-algebra}. This is the failure in the generation step marked for verification at cote~79, scans~81--82.
\end{example}

\begin{example}[Unit generation is necessary for the matrix conclusion]\label{ex-basis-f2-product}
Let $A=\F_2\times\F_2$. Its only unit is $(1,1)$, which does not generate its additive group. Let $\sigma$ swap the two factors, and apply $\sigma$ to both coordinates of a vector in $A^2$. This defines a bijection $F$ on primitive vectors. It preserves basis determinants, additions, and hence triangles, and unit equivariance is automatic. It fixes $e_1$ and $e_2$, but is not the identity: it sends $a=((1,0),(0,1))^t$ to $((0,1),(1,0))^t$. These vectors are primitive because their two coordinates sum to $1_A$. Moreover, $\det(a,e_1+e_2)=1_A$, so $a$ lies in the same component as $e_1,e_2$, via $e_1+e_2$. Any matrix agreeing with $F$ on that component would fix its standard basis and hence be the identity, contrary to its value at $a$. Thus even the componentwise matrix conclusion fails without unit generation. This does not assert failure of the additive-envelope theorem for this ring.
\end{example}

\begin{example}[An additive automorphism need not preserve triangles]\label{ex-basis-f4-additive}
Let $K=\F_4=\F_2(\alpha)$ with $\alpha^2+\alpha+1=0$. The map
\[
                         T(u,v)=(u,v+u^2)
\]
is additive and satisfies $T^2=\id$. The vectors $a=(1,1)^t$ and $b=(\alpha,\alpha^2)^t$ form a basis, since $\det(a,b)=\alpha^2-\alpha=1$. But
\[
                         T(a)=(1,0)^t,\qquad T(b)=(\alpha,0)^t
\]
are dependent. Thus $T$ fails to preserve the triangle of $a,b$. This disproves the unrestricted assertion about additive automorphisms at cote~79, scan~84. It is separate from the exactness question: an additive presentation of $K^2$ does not force each additive automorphism to preserve which pairs are bases.
\end{example}

\begin{example}[Unit equivariance cannot be omitted]\label{ex-basis-frobenius}
Over $K=\F_4$, coordinatewise Frobenius $F(a_1,a_2)=(a_1^2,a_2^2)$ is a bijection of primitive vectors, preserves bases and their triangle sums, and fixes the standard basis. It is not $K$-linear: if $u\in\F_4\setminus\F_2$, then $F(ue_1)=u^2e_1\ne uF(e_1)$. The graph is connected, as for every field. Thus triangle preservation on its own does not imply the matrix conclusion, even under additive generation by units. This example preserves the triangle structure, unlike the additive map in Example~\ref{ex-basis-f4-additive}; the two missing hypotheses are different.
\end{example}

\begin{corollary}[Fields, integers, and finite residue rings]\label{cor-basis-arithmetic}
For a field $K$, $q_K:\U(K^2)\to K^2$ is an isomorphism, and every unit-equivariant triangle symmetry is induced by a unique element of $\GL_2(K)$. For $A=\Z$ or $\Z/n\Z$, $n\ge2$, the same conclusions hold. In those two arithmetic cases every antipodal triangle symmetry is already $A$-linear.
\end{corollary}
\begin{proof}
A field is additively generated by its nonzero elements, all of which are units. Its basis graph is connected: independent vectors are adjacent, and dependent nonzero vectors have a common vector outside their line. Thus Theorems~\ref{thm-basis-envelope} and~\ref{thm-basis-symmetries} apply.

For $\Z$ and $\Z/n\Z$, the additive-envelope assertion, including characteristic two, is the exact statement of \citet[Theorem~7.1]{Triangulations2026}. Both rings are additively generated by $1$, so Theorem~\ref{thm-basis-envelope} also implies that their basis graphs are connected. An antipodal triangle symmetry satisfies the partial-addition equations by the proof of Lemma~\ref{lem-basis-triangle-addition}. The universal presentation therefore extends it to an additive automorphism of $A^2$. Every additive homomorphism of a $\Z$-module or a $\Z/n\Z$-module is automatically $A$-linear, by repeated addition and negation. This proves the stronger last statement without an additional scalar-unit assumption.
\end{proof}

\section{Scope, remaining questions, and checks}

Theorems~\ref{thm-basis-envelope} and~\ref{thm-basis-symmetries} answer the rank-two questions under additive unit generation. The exact obstructions are the same connected components, but they enter in different ways: the additive envelope is a direct sum over components, whereas its triangle symmetries involve an unrestricted product of component stabilizers. The circle and three-sphere examples consequently have both large additive kernels and independently variable symmetries.

The unit-generation hypothesis has two distinct uses. It makes the telescoping increment map additive on all scalars, and it turns an additive unit-equivariant map into an $A$-linear map. Example~\ref{ex-basis-f2-product} shows that the second conclusion fails in its absence. It does not determine the sharp ring hypothesis for the first conclusion. Characterizing the additive presentation when the units generate a proper additive subgroup remains open here: the proof of Lemma~\ref{lem-basis-increments} then controls only those increments, and no assertion identifies the remaining generators or relations.

Grothendieck's marginal question at cote~79, scan~83 also asks for free modules of higher rank. Our argument uses a complementary vector and the fact that a basis is an edge; it proves no arbitrary-rank statement. A higher-rank formulation must specify which primitive pairs support an addition and how their completions are connected. No theorem for arbitrary projective modules or for schemes over a base is asserted.

The decisive additive step was tested by constructing primitive vectors and basis pairs directly in finite ring tables and computing the integer relation matrix of \eqref{eq-basis-relations}. The tests include characteristic two, zero divisors, and nilpotents. Exhaustive small automorphism enumerations test the matrix classification independently of its formula. Deliberately false variants remove unit generation, remove unit equivariance, or replace basis additions by unrestricted primitive additions; they fail in the expected examples. Exact winding calculations provide finite polygonal controls. These computations test definitions and adverse cases; the infinite-ring presentation and arbitrary compact-space assertions are proved in Sections~3--5, not certified by finite enumeration. The program \emph{Basis-triangle definition checks} and its independent companion, with all inputs and expected outputs, are recorded in the \href{\workbenchurl}{series workbench}.

\section*{Method and public record}

\emph{Who did what.} The mathematics and text were produced by GPT-6 Astra (OpenAI), ChatGPT Pro mode, on 2 December 2026, with presentation revised on 3 December 2026. On 4~December~2026 the abstract, the opening of the first section and this section were rewritten by Claude Fable~5.2 (Anthropic) at effort max, without change to any statement or proof. No human has checked the mathematics.

\emph{Checks.} A separate instance of the same model reconstructed Theorems~\ref{thm-basis-envelope}--\ref{thm-basis-functions} from their statements before seeing these proofs. Its independent finite tests and isolated replay agree with the stated conclusions. A whole-paper referee reading, literature comparison, source check, and inspection of every rendered page were completed by a separate instance of the same model. The finite tests are described at the end of the preceding section.

\emph{Records.} The \href{\workbenchurl}{series workbench} is the intended deposit location for the programs and proof-check records; the \href{\recordurl}{mathematics workbench register} is the address of their permanent record. The text is dedicated to the public domain under CC0~1.0.

\end{document}